\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,graphicx,booktabs}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!45!black,urlcolor=blue!45!black,citecolor=blue!45!black]{hyperref}
\usepackage{xcolor}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}{Corollary}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\newcommand{\E}{\mathbb E}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathcal C}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\Cs}{C_*}
\title{Microscopic crossover bounds for sparse bosonic rotors}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{9 November 2026}
\hypersetup{pdftitle={Microscopic crossover bounds for sparse bosonic rotors},pdfauthor={Mark Gladden},pdfsubject={C158 microscopic finite particle crossover development}}
\begin{document}
\maketitle
\begin{abstract}
We give a two-sided, finite-particle estimate for the leading ground energy of sparse collective bosonic rotors. The comparison function is an explicit one-dimensional minimum, derived directly from the microscopic quadratic form rather than assumed through a particle-to-functional limit. A configuration-dependent completed square gives a lower error of order $(\lambda/N^2)^{1/9}$ after division by the energy scale $\lambda$. Periodized correlated Gaussian densities give an upper error with explicit particle-number, interaction, parity, and selector terms. The estimate resolves the critical simultaneous scale left open by the earlier antipodal bound and supplies paths to the isotropic coefficient for every fixed sparse exponent $p>1$. It does not determine exact ground-state empirical measures or the finer triangle--pentagon residual. The inherited microscopic bridge and joined effective hierarchy at that finer scale remain conditional.
\end{abstract}

\section{Model and finite particle theorem}
Write $\T=\R/(2\pi\mathbb Z)$ and use normalized Haar measure. Set $\rho_k=\sum_{j=1}^N e^{ik\theta_j}$ and $m_k=\rho_k/N$. We first permit independent nonnegative parameters $\sigma,\tau,\gamma$ and consider
\begin{equation}\label{eq:H}
H_{N,\lambda,\sigma,\tau,\gamma}
=-\frac{\lambda^2}{2N}\Delta+\frac12|\rho_1|^2
 +\frac{\lambda\sigma}{8}|m_2|^2
 +\frac{\lambda\tau}{32}|m_4|^2+\lambda\gamma|m_3|^2,
\qquad \lambda>0.
\end{equation}
Let $e_N$ be the infimum of its quadratic form on normalized permutation-symmetric $H^1(\T^N)$ amplitudes. Diagonal self terms in $|\rho_k|^2$ are retained. This is a fixed circle, not a growing-box limit. Define
\begin{equation}\label{eq:C}
f(x)=\frac12\sqrt{1+\sqrt{1-x}},\qquad
\C(\sigma,\tau)=\min_{0\le x\le1}
\left\{f(x)+\frac{\sigma x}{8}+\frac{\tau}{32}(2x-1)_+^2\right\}.
\end{equation}
Put $d_N=0$ when $4\mid N$ and $d_N=1$ when $N\equiv2\pmod4$, and $\Cs=3/2^{10/3}$.

\begin{theorem}[Microscopic crossover bracket]\label{thm:main}
For every integer $N\ge1$ and $0<\lambda\le\sqrt N/8$,
\begin{equation}\label{eq:lower}
\frac{e_N}{\lambda}\ge\C(\sigma,\tau)
 -\frac32\left(\frac{\lambda}{N^2}\right)^{1/9}.
\end{equation}
For every even $N\ge6$, every $\lambda>0$, and every $t>0$,
\begin{align}\label{eq:rawupper}
\frac{e_N}{\lambda}\le\C(\sigma,\tau)
 &+\frac{d_N}{\sqrt{2N}}+\frac{\lambda}{8t}+\frac{Nt^2}{4\lambda}
 +\frac{\sigma(t/2+t^2)+\tau(t/2+4t^2)}{N}\notag\\
 &+d_N\left(\frac{\sigma}{2N}+\frac{\tau}{8N}\right)
 +\gamma\min\left\{1,\frac{9t+81t^2/2}{N}\right\}.
\end{align}
In particular, with $s=\sigma+\tau$,
\begin{align}\label{eq:adaptive}
\frac{e_N}{\lambda}\le\C(\sigma,\tau)
 &+\Cs(N\lambda)^{1/3}+\frac58\sqrt{\frac{\lambda s}{N}}+4\lambda+\gamma\notag\\
 &+d_N\left(\frac1{\sqrt{2N}}+\frac{\sigma}{2N}+\frac{\tau}{8N}\right).
\end{align}
All bounds are quadratic-form bounds. Their constants do not depend on the parameters.
\end{theorem}
The theorem compares the actual bosonic energy with a scalar function. It is not an equality at fixed parameters, a many-body numerical diagonalization, or a formal certification of the entire operator proof. The upper theorem excludes $N=2,4$; in particular four equally weighted particles cannot have $m_1=m_2=m_4=0$ simultaneously, as required for the isotropic reference used below.

The earlier lineage proves the single-mode bracket
\begin{equation}\label{eq:old}
\frac\lambda2\sqrt{1+\frac{\lambda^2}{4N^2}}-\frac{\lambda^2}{4N}
\le e_N^0(\lambda)\le\frac\lambda2+\Cs N^{1/3}\lambda^{4/3}
\end{equation}
for even $N\ge2$~\cite{lineage}. Bounding the extra penalties in operator norm then settles the regime $\tau\to0$. The present result retains their competition with the covariance cost, including finite nonzero $\tau$ and an explicit route to the isotropic coefficient. The fixed-four rotor model, collinear selection, quartic soft scale, positive-test-function lower method, and Fisher-information symmetrization are established ingredients~\cite{ghs,mouchet,rougerie}; no priority claim for those ingredients is made. The extension established here is the microscopic comparison with \eqref{eq:C} and its uniform additive remainder. The broader prior-art comparisons, including Rao's complete-graph rotor and correlated-state setting, remain in the retained manuscript~\cite{lineage}; they are not displaced by this quantitative extension.

\section{The moment envelope}
For a circle law $\mu$, put $r=|\int e^{2i\theta}d\mu|$. The matrix
$A_\mu=\int d(\theta)d(\theta)^\top d\mu$, with $d=(-\sin\theta,\cos\theta)^\top$, has eigenvalues $(1\pm r)/2$. Hence
\begin{equation}\label{eq:trace}
\frac12\tr\sqrt{A_\mu}=f(r^2).
\end{equation}
For $Z=e^{2i\theta}$, the complex variance inequality gives
\begin{equation}\label{eq:moment}
|\E Z^2-(\E Z)^2|\le\E|Z-\E Z|^2=1-|\E Z|^2,
\qquad |m_4(\mu)|\ge(2r^2-1)_+.
\end{equation}
These bounds are sharp over probability measures. For $x\ge1/2$, use equal $Z=e^{\pm i\beta}$ with $\cos\beta=\sqrt x$. For $x\le1/2$, mix weight $\sqrt{2x}$ of the equal pair $Z=e^{\pm i\pi/4}$ with the uniform $Z$-circle law. In both cases an antipodal lift to the $\theta$-circle makes all odd moments zero. Thus \eqref{eq:C} is the exact minimum of the covariance cost and the two even penalties over circle laws, with or without the additional condition $m_1=0$.

This probability-measure statement is not a claim that all minimizers are empirical measures of $N$ equally weighted particles. The finite-particle upper proof handles that issue separately. Since $f$ is concave on $[0,1]$, $f(x)+\sigma x/8$ is concave on $[0,1/2]$. A minimizer of \eqref{eq:C} can therefore always be selected in $\{0\}\cup[1/2,1]$.

\section{A covariance-dependent lower square}
Write $H_0=H_{N,\lambda,0,0,0}$. For a configuration, write $S=\sum_j(\cos\theta_j,\sin\theta_j)^\top$,
$A=N^{-1}\sum_jd_jd_j^\top$, and for $\eta>0$ let
\begin{equation}
B=(A+\eta I)^{-1/2},\qquad q_j=\lambda^{-1}d_j^\top BS.
\end{equation}
For a smooth normalized complex amplitude, expanding $\int|\nabla\psi+q\psi|^2$ and integrating by parts gives
\begin{equation}\label{eq:square}
\langle H_0\rangle_\psi\ge
\left\langle\frac{\lambda^2}{2N}\operatorname{div}q
 +\frac12|S|^2-\frac{\lambda^2}{2N}|q|^2\right\rangle_\psi.
\end{equation}
Direct differentiation, including the derivative of $B$, makes the expression on the right
\begin{align}\label{eq:localenergy}
\frac\lambda2\tr(BA)
+\frac\eta2 S^\top(A+\eta I)^{-1}S
-\frac\lambda{2N}S^\top BS
+\frac\lambda{2N}\sum_jd_j^\top(\partial_jB)S.
\end{align}
Indeed $\sum_jd_j'=-S$, $\sum_jd_jd_j^\top=NA$, and
$I-BAB=\eta(A+\eta I)^{-1}$.

The inverse-square-root resolvent integral implies
\begin{equation}
\norm{D(X^{-1/2})[E]}\le\frac{\norm E}{2\eta^{3/2}}
\quad\hbox{for }X\succeq\eta I.
\end{equation}
For completeness, differentiate
$X^{-1/2}=\pi^{-1}\int_0^\infty u^{-1/2}(X+uI)^{-1}du$;
the norm of the differentiated integral is bounded by
$\pi^{-1}\norm E\int_0^\infty u^{-1/2}(\eta+u)^{-2}du
=\norm E/(2\eta^{3/2})$.
Since $\norm{\partial_jA}\le2/N$, the last two terms of \eqref{eq:localenergy} are bounded below by
\begin{equation}
-\frac\lambda{2N\sqrt\eta}|S|^2
-\frac\lambda{2N\eta^{3/2}}|S|.
\end{equation}
Also $0\preceq A\preceq I$. If
\begin{equation}\label{eq:reserve}
\frac\lambda N\le\frac{\eta^{3/2}}{2(1+\eta)},
\end{equation}
the positive quadratic term leaves at least
$\eta|S|^2/[4(1+\eta)]$. Completing its square with the linear error costs at most
$\lambda^2(1+\eta)/(4N^2\eta^4)$.
For each $a\ge0$, $a/\sqrt{a+\eta}\ge\sqrt a-\sqrt\eta$.
Using the two eigenvalues and adding the even penalties therefore gives
\begin{equation}\label{eq:etalower}
\frac{e_N}{\lambda}\ge\C(\sigma,\tau)-\sqrt\eta
 -\frac{\lambda(1+\eta)}{4N^2\eta^4}.
\end{equation}
The selector is nonnegative and was discarded. Choose
$\eta=(\lambda/N^2)^{2/9}$. The hypothesis $\lambda\le\sqrt N/8$ implies $\eta\le1$ and \eqref{eq:reserve}: equivalently,
$(\lambda/\sqrt N)^{2/3}\le1/4\le1/[2(1+\eta)]$.
Equation~\eqref{eq:etalower} now yields \eqref{eq:lower}.
For every fixed $\eta>0$, $q$ is smooth and bounded on the torus. Density extends the argument to $H^1$, and restriction to bosonic amplitudes preserves it.

\section{Correlated Gaussian upper states}
\subsection{A block estimate with constant diagonal}
Consider a block of $n$ centers $\theta_j^0$ satisfying $\sum_j e^{i\theta_j^0}=0$. Let its centered Gaussian displacement have positive covariance $\Sigma\preceq tI$ and constant diagonal $\Sigma_{jj}=d$. For $w_j=e^{ik\theta_j^0}$, the exact Gaussian formula is
\begin{equation}\label{eq:gaussian}
\E|\rho_k|^2=e^{-k^2d}\sum_{i,j}w_i\overline w_j e^{k^2\Sigma_{ij}},
\qquad \E\rho_k=e^{-k^2d/2}\sum_jw_j.
\end{equation}
Since $|\Sigma_{ij}|\le d$, the exponential remainder satisfies
$|e^{k^2\Sigma_{ij}}-1-k^2\Sigma_{ij}|
\le(k^4/2)\Sigma_{ij}^2e^{k^2d}$.
The linear quadratic form is nonnegative and at most $k^2nt$. With complex variance defined by $\Var(Z)=\E|Z-\E Z|^2$, this gives
\begin{equation}\label{eq:variance}
\Var(\rho_k)\le n(k^2t+k^4t^2/2).
\end{equation}
At $k=1$, let $D$ be the $2\times n$ matrix of columns $d_j$ evaluated at the centers, and let $a_\ell>0$ be the nonzero eigenvalues of $DD^\top/n$. Give the associated orthogonal directions in $\R^n$ variances $v_\ell$ and all remaining directions variance $t$. Since the center sum vanishes,
\begin{equation}\label{eq:firstmoment}
\E|\rho_1|^2\le n\sum_\ell a_\ell v_\ell+\frac12\tr\Sigma^2.
\end{equation}
The global kinetic coefficient remains $\lambda^2/(2N)$ even when $n<N$. Choose
\begin{equation}\label{eq:v}
v_\ell=\min\left\{t,\frac{\lambda}{2\sqrt{Nna_\ell}}\right\}.
\end{equation}
The kinetic cost and the quadratic part of the potential on each hard direction are at most
$\frac\lambda2\sqrt{n/N}\sqrt{a_\ell}+\lambda^2/(8Nt)$.
For an unclipped variance the first term is exact; when clipped, its potential term is at most half the first term, and the displayed extra kinetic allowance suffices. The soft directions cost $\lambda^2/(8Nt)$ each. The block consequently has first-mode energy at most
\begin{equation}\label{eq:block}
\frac\lambda2\sqrt{\frac nN}\tr\sqrt{A_{\rm block}}
 +\frac{n\lambda^2}{8Nt}+\frac{nt^2}{4}.
\end{equation}
Zero eigenvalues are simply soft directions; no inverse of a singular covariance is taken.

\subsection{Reference configurations and parity}
Choose a scalar minimizer $x\in\{0\}\cup[1/2,1]$. For $x\ge1/2$ put $r=\sqrt x$ and choose $\alpha$ with $\cos(2\alpha)=r$. Four equally populated centers
$\alpha,-\alpha,\pi+\alpha,\pi-\alpha$
have $m_2=r$, $m_4=2x-1$, and $m_1=m_3=0$. For a block size divisible by four, the two nonzero hard projectors have diagonal $1/n$, because $\sin^2\theta_j^0$ and $\cos^2\theta_j^0$ are constant. At the rank-one endpoint the remaining projector also has diagonal $1/n$. Thus \eqref{eq:v} produces the required constant diagonal.

If $4\mid N$, use one such block. If $N\equiv2\pmod4$, use an independent block of size $n=N-2$ and an antipodal pair centered at $0,\pi$. Each block separately has constant diagonal and zero first-mode mean. Their first-mode cross expectation therefore vanishes. There is no assertion of constant diagonal across the two blocks. Summing \eqref{eq:block} bounds their leading term by
$\lambda f(x)+\lambda/\sqrt{2N}$ and leaves the common errors
$\lambda^2/(8t)+Nt^2/4$.
The full center second and fourth moments increase by at most $2/N$, so their squared values increase by at most $4/N$. This yields the parity terms $\sigma/(2N)+\tau/(8N)$ in \eqref{eq:rawupper}.

For $x=0$, use the regular $N$-gon. For even $N\ge6$ its Fourier moments of orders 1 through 4 vanish, $A=I/2$, and the two hard variances coincide. The sum of their projectors has constant diagonal $2/N$, so the same Gaussian estimate applies without a parity term.

For every reference used here, each block's even-mode center sums are real and nonnegative. Gaussian damping in \eqref{eq:gaussian} cannot increase the magnitude of their sum. Independence and \eqref{eq:variance} give the total tail error
\begin{equation}
\frac{\sigma(t/2+t^2)+\tau(t/2+4t^2)}{N}.
\end{equation}
Each block has zero third-mode center sum, so the selector costs at most
$\gamma\min\{1,(9t+81t^2/2)/N\}$ after normalization by $\lambda$.

Finally periodize the joint Gaussian density onto $\T^N$ and average the density over particle permutations. Cauchy--Schwarz gives a Dirichlet integral at most $\tfrac14\tr\Sigma^{-1}$ before averaging; convexity of Fisher information prevents an increase under averaging. Symmetric multiplication expectations are unchanged. The square root of the averaged density is a smooth normalized bosonic pure-state amplitude. These operations establish \eqref{eq:rawupper} without an assumption about the exact ground-state shape.

\subsection{An adaptive width}
For $s>0$, take
\begin{equation}
t=\min\left\{t_0,\sqrt{\frac{\lambda N}{s}}\right\},
\qquad t_0=\left(\frac{\lambda^2}{4N}\right)^{1/3}.
\end{equation}
Since $1/\min(u,v)\le1/u+1/v$, the kinetic and soft-quartic terms are bounded by
$\Cs(N\lambda)^{1/3}+\tfrac18\sqrt{\lambda s/N}$.
The linear tail term is at most $\tfrac12\sqrt{\lambda s/N}$, and the quadratic tail term is at most $4st^2/N\le4\lambda$. This proves \eqref{eq:adaptive}. If $s=0$, take $t=t_0$ and the same displayed bound remains valid. This adaptive choice is essential when the tail coefficients grow; freezing $t=t_0$ would unnecessarily restrict the admissible sparse exponents.

\section{Simultaneous sparse limits}
The original sparse model is recovered by fixing $p>1$, $\kappa\ge0$ and setting
\begin{equation}\label{eq:sparsemap}
\lambda=c\sqrt\epsilon,\quad
\sigma=\frac{N^2\epsilon^p}{\lambda},\quad
\tau=\frac{N^2\epsilon}{\lambda},\quad
\gamma=\frac\kappa2\sqrt\epsilon\,c^{1/3}.
\end{equation}
Then \eqref{eq:H} is exactly
$-c^2\epsilon\Delta/(2N)+|\rho_1|^2/2+\epsilon^p|\rho_2|^2/8+\epsilon|\rho_4|^2/32+\epsilon\kappa c^{4/3}|m_3|^2/2$.
In particular $\sigma/\tau=\epsilon^{p-1}$: independent finite positive values of both coefficients are not generic accessible limits when $\epsilon\to0$.

\begin{corollary}[A sufficient microscopic regime]\label{cor:regime}
Along $N\to\infty$ with $4\mid N$, suppose $c,\epsilon\to0$, $N\lambda\to0$, and $N\epsilon\to0$. Then
\begin{equation}\label{eq:match}
\frac{e_N(c,\epsilon)}{c\sqrt\epsilon}-\C(\sigma_N,\tau_N)\longrightarrow0.
\end{equation}
For general even $N$, the same conclusion follows if additionally
$d_N(\sigma_N+\tau_N)/N\to0$.
\end{corollary}
\begin{proof}
The lower remainder vanishes and its scale condition eventually holds. In the upper bound,
$\lambda(\sigma+\tau)/N=N(\epsilon+\epsilon^p)\to0$;
$\lambda\to0$ and $\gamma\to0$ as well. The displayed parity condition removes the remaining terms.
\end{proof}
These are sufficient conditions, not necessary crossover boundaries. The divisibility condition in the first statement concerns the construction; it is not a claim that exact energies have a physical mod-four transition.

\begin{corollary}[The critical first scale]\label{cor:critical}
Fix $a>0$ and $T>0$. Along every even-$N$ sequence, let
\begin{equation}
c_N=N^{-a},\qquad \epsilon_N=T^2N^{-(2a+4)}.
\end{equation}
For every fixed $p>1$, $\kappa\ge0$,
\begin{equation}
\frac{e_N}{c_N\sqrt{\epsilon_N}}\longrightarrow\C(0,T).
\end{equation}
\end{corollary}
Here $\tau=T$, $\sigma=T\epsilon^{p-1}\to0$, and the explicit errors of Theorem~\ref{thm:main} vanish. The function $\C(0,T)$ tends to $1/2$ as $T\downarrow0$ and to
\begin{equation}\label{eq:plateau}
f(1/2)=\frac12\sqrt{1+\frac1{\sqrt2}}\simeq0.6532814824
\end{equation}
as $T\to\infty$. For finite $T>0$, it lies strictly between these values. Positivity of the penalty excludes equality at $1/2$; the negative right derivative of $f$ at $1/2$, compared with the quadratic penalty there, gives strict inequality below $f(1/2)$. Thus the critical scale is not obtained by merely restating the coefficient-$1/2$ regime.

\begin{corollary}[A second scale reaching the isotropic coefficient]\label{cor:second}
Fix $p>1$, $S>0$, and
$b>\max\{1,3/p,2/(p-1/2)\}$. Along $4\mid N$, set
\begin{equation}
\epsilon_N=N^{-b},\qquad c_N=S^{-1}N^{2-b(p-1/2)}.
\end{equation}
Then
\begin{equation}\label{eq:second}
\frac{e_N}{c_N\sqrt{\epsilon_N}}
\longrightarrow\min\left\{\frac1{\sqrt2},f(1/2)+\frac S{16}\right\}.
\end{equation}
\end{corollary}
Indeed $\sigma=S$, $\tau=SN^{b(p-1)}\to\infty$,
$N\lambda=S^{-1}N^{3-bp}\to0$, and $N\epsilon\to0$.
Compactness in \eqref{eq:C} forces every limiting minimizer into $[0,1/2]$ as $\tau\to\infty$. Concavity there leaves its two endpoints, proving \eqref{eq:second}. The crossover value is
\begin{equation}
S_*=16\left(\frac1{\sqrt2}-f(1/2)\right)\simeq0.8612047800.
\end{equation}
For $S\ge S_*$ the exact microscopic energy has leading coefficient $1/\sqrt2$ on these schedules. This is a leading-energy statement. It neither proves that ground states are isotropic nor resolves a finite-parameter phase boundary.

\begin{figure}[tb]
\centering\includegraphics[width=\textwidth]{results/crossover_envelope.pdf}
\caption{Leading crossover coefficients, not finite-particle eigenvalues. Left: numerical evaluation of the exact scalar minimum $\mathcal C(0,\tau)$ on a logarithmic horizontal axis; the dashed line is $f(1/2)$. Right: the explicit limiting envelope $\min\{1/\sqrt2,f(1/2)+S/16\}$, with its threshold $S_*$. Corollaries 2 and 3 supply microscopic schedules attaining these coefficients. The numerical script and data are included; no many-body diagonalization is used.}\label{fig:envelope}
\end{figure}

\section{The finer inherited hierarchy remains conditional}
The retained manuscript and supplement~\cite{lineage} distinguish the microscopic bridge from the subsequent effective analysis. We retain that distinction. For a circle law $\mu$ let $J(\mu)=\int|(\sqrt f)'|^2dm$ when $d\mu=f\,dm$ and $\sqrt f\in H^1(\T)$, and $J=+\infty$ otherwise. Put
$\mathcal P=\{\mu:m_1=m_2=m_4=0\}$ and
$d_k=(-\sin k\theta,\cos k\theta)^\top$.
Let $\Gamma_\epsilon(\mu)$ be the Gram matrix of
$(d_1,\epsilon^{p/2}d_2,\sqrt\epsilon d_4)$.
The inherited fixed-parameter bridge asserts, separately, that for fixed $c,\epsilon>0$,
\begin{equation}\label{eq:bridge}
\lim_{N\to\infty}e_N(c,\epsilon)=
\inf_{\mu\in\mathcal P}\left\{
\frac{c^2\epsilon}{2}J(\mu)
+\frac{c\sqrt\epsilon}{2}\tr\sqrt{\Gamma_\epsilon(\mu)}
+\frac{\epsilon\kappa c^{4/3}}2|m_3|^2\right\}.
\end{equation}
It is not proved by Theorem~\ref{thm:main}. For $B_\mu=\int d_1d_4^\top d\mu$, $C_\mu=\int d_4d_4^\top d\mu$, the archived Schur covariance is $D_\mu=C_\mu-2B_\mu^\top B_\mu$ on $\mathcal P$. The fixed-domain matrix limit and joined effective liminf/recovery are further inputs to the proposed value
\begin{equation}\label{eq:hierarchy}
\lim_{c\downarrow0}\lim_{\epsilon\downarrow0}
\frac{\lim_{N\to\infty}e_N-c\sqrt\epsilon/\sqrt2}{\epsilon c^{4/3}}
=\min\left\{\frac34 3^{2/3}+\frac\kappa2,\frac34 5^{2/3}\right\}.
\end{equation}
Equations~\eqref{eq:bridge} and \eqref{eq:hierarchy} remain conditional context. Their retained source locators are \texttt{FIXED\_MODE\_BRIDGE.md}, \texttt{SPARSE\_MODE\_LIMIT.md}, \texttt{SHARP\_SELECTION.md}, and \texttt{ACTUAL\_LAW\_ALIGNMENT.md} in the original manuscript evidence archive. The original package and latest manuscript are preserved unchanged alongside this development.

In particular, $o(\lambda)$ control does not imply $o(\epsilon c^{4/3})$ control. Their ratio is
$\lambda/(\epsilon c^{4/3})=1/(\sqrt\epsilon c^{1/3})\to\infty$.
Our positive result recovers the leading isotropic coefficient on explicit simultaneous schedules; it does not certify the triangle--pentagon residual. Conversely, the earlier schedules $c=N^{-a}$, $\epsilon=N^{-b}$ with $b>2a+4$ still have coefficient $1/2$ and residual diverging to minus infinity. Both mechanisms coexist within the enlarged microscopic picture.

\section{Verification and remaining questions}
The proofs above are analytic statements about the microscopic form. Gaussian references are trial-state constructions, not descriptions of every exact ground state. No excitation, tunneling, condensation, or empirical-concentration theorem is asserted. The sufficient error regime and the powers in the lower remainder are not claimed to be optimal. The parity terms reflect the present trial and can be an obstruction to applying its all-even estimate when the coefficients diverge, without proving any physical parity effect.

The historical eleven inherited Lean modules and seven later mathematical modules retain only their recorded scope and historical build status. They are not automatically reverified by this development. Any fresh scoped formal checks are listed separately with their exact declarations and excluded analytic steps. In particular the operator square, matrix differentiation under the integral, Gaussian probability construction, and limiting assembly are not promoted to fully formal theorems by scalar algebra checks. Independent proof reviews and numerical diagnostics accompany the development; numerical evaluations of \eqref{eq:C} are not microscopic eigenvalues.


\begin{thebibliography}{9}
\bibitem{lineage} M. Gladden, \emph{Uniform bosonic rotor energy bounds and a conditional sparse hierarchy comparison}, revision 7, 6 November 2026, and its supplement. Candidate C158 / ABPH531-20261015-002-c012a. Supplied private manuscript and Original--DRE4 evidence archive; no public deposit is asserted.
\bibitem{ghs} K. Gregor, D. A. Huse, and S. L. Sondhi, Spin-nematic order in the frustrated pyrochlore-lattice quantum rotor model, \emph{Phys. Rev. B} \textbf{74}, 024425 (2006), \href{https://doi.org/10.1103/PhysRevB.74.024425}{doi:10.1103/PhysRevB.74.024425}.
\bibitem{mouchet} A. Mouchet, Upper and lower bounds for an eigenvalue associated with a positive eigenvector, \href{https://arxiv.org/abs/math/0505541}{arXiv:math/0505541} (2005), Theorem 1.
\bibitem{rougerie} N. Rougerie, On two properties of the Fisher information, \href{https://arxiv.org/abs/1912.03150v3}{arXiv:1912.03150v3} (2020).
\end{thebibliography}
\end{document}